\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=27mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Maximum four-general sets in PG(5,4) and six-point exchanges},pdfauthor={Bernardo Quintero},pdfsubject={Finite geometry and coding theory},pdfkeywords={four-general sets, quaternary linear codes, exchange graphs}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\PG}{\mathrm{PG}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\PGamL}{\mathrm{P\Gamma L}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\St}{\mathrm{Stab}}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Maximum four-general sets in \(\PG(5,4)\)\\and six-point exchanges}
\author{\href{https://orcid.org/0009-0001-4667-150X}{Bernardo Quintero}}
\date{22 December 2026}
\begin{document}
\maketitle

\begin{abstract}
There are two ways, up to projective equivalence, to choose 21 points in
\(\PG(5,4)\) with no four in a plane. One is transitive and the other
has a distinguished triangle. We give a finite classification by counting
normalizations of hyperplane sections. A second count determines how the
maximum sets intersect. Replacing six points at a time suffices to pass
between any two maximum sets, and five never suffice for a single move.
We describe the small grids that make these exchanges possible.
\end{abstract}
\begin{quote}\small
\end{quote}

\section{Which sets attain the maximum?}

How many ways can one choose 21 points in \(\PG(5,4)\) with no four
in a plane? Given one such set, how many points must we change to
obtain another?

A set of at least four points is \emph{four-general} if every four
distinct points have linearly independent representatives. We deduce
the spanning property for sets of size 21 in Section~\ref{sections}.
A four-general set is \emph{complete} if no point can be added to it.
We classify the sets under the projective semilinear group
\(G=\PGamL(6,4)\) and its linear subgroup. When we count intersections
we work with actual point sets, before any change of coordinates.

Pavese~\cite[\S4.2, Theorem~4.6]{P} gives a complete 21-point
example. Feulner~\cite[Theorem~3]{F} excludes a quaternary
\([22,16,5]\) code. This proves optimality, since the columns of
any 22-point example would form a parity-check matrix of rank six
with every four columns independent and some five dependent
(Section~\ref{sections}). Zhang~\cite{Z} also gives an upper bound
of 21. Lu, Yang, Fu and Song~\cite[\S8, p.~14]{LYFS} ask for a
classification of the complete 21-point sets. They give the order
of the linear stabilizer of Pavese's example in Remark~7.4.

\begin{theorem}\label{class}
The 21-point four-general sets in \(\PG(5,4)\) form two orbits \(A,B\)
under \(\PGL(6,4)\), and the same two orbits under \(G\).
Their stabilizers in \(G\) and the corresponding point orbits are
\[
\begin{array}{cccc}
\toprule
 & \St_G & |\St_{\PGL(6,4)}| & \text{point orbit sizes}\\ \midrule
 A&C_3\times S_3&9&3,18\\
 B&\mathrm{AGL}(1,7)\times S_3&126&21\\
\bottomrule
\end{array}
\]
Both sets are complete. The second orbit contains Pavese's example.
\end{theorem}

Equivalently, Theorem~\ref{class} classifies linear
\([21,15,5]_4\) codes up to monomial equivalence, with the same
answer if field automorphisms are allowed. Indeed, row operations on
a parity-check matrix change its basis, while column permutations and
nonzero column scalings leave the projective set unchanged. Dually we
classify projective \([21,6]_4\) codes of dual distance at least five.
An unrestricted classification of \([21,6,12]_4\) codes would be a
different problem.

A set of 21 points might have many descriptions by a hyperplane
section. We recover the multiplicity of each description by marking a
five-point circuit in the section. This lets us prove completeness of
the list by a single integer identity. Sections~\ref{sections} and
\ref{mass} give the count. Section~\ref{distribution} turns to
intersections, and Sections~\ref{exchanges} and \ref{within} describe
the resulting moves.

\subsection*{Two models}

Use column coordinates \((a_0,a_1,a_2;b_0,b_1,b_2)\) and write
\(\omega^2+\omega+1=0\). Let \(X\) act on both triples by
\((u,v,s)\mapsto(\omega s,u,v)\), and let \(Z\) act on each by
\((u,v,s)\mapsto(u,\omega v,\omega^2s)\). Put
\[
 p=(1,0,0;1,1,1),\qquad r=(\omega,\omega,1;1,1,1).
\]
A representative of \(A\) consists of the first three coordinate
points and
\[
 \{[X^i Z^j p],[X^i Z^j r]:0\le i,j<3\}.
\]
The two nine-point \(\la X,Z\ra\)-orbits are distinguished by the
number of nonzero entries in the first triple. They merge under the
full semilinear stabilizer. Although \(X,Z\) commute projectively,
\(ZX=\omega XZ\), so no rescaling makes the two lifts commute.
For \(B\), view \(\F_{64}^2\) as a six-dimensional \(\F_4\)-space
and take the points \([x,x^{-2}]\) for \(x\ne0\). Replacing \(x\)
by a nonzero \(\F_4\)-multiple gives the same point.

Here and below our computations use digits \(0,1,2,3\) for
\(0,1,\omega,\omega^2\), respectively. A vector with digits \(d_i\)
is recorded as \(\sum_{i=0}^5 d_i4^i\). The first nonzero digit of a
projective representative is 1. The following two standard representatives
will also be denoted by \(A,B\) when the distinction from their orbits
is clear. Each row extends the common list
\[
 1,\ 4,\ 16,\ 64,\ 85,\ 256,\ 329,\ 829,\ 1024,\ 2225.
\]
\begin{align*}
 A:\quad &356,\ 1049,\ 1204,\ 1669,\ 1860,\ 1949,\ 2625,\ 2937,\ 2960,\ 3545,\ 3757,\\
 B:\quad &993,\ 1429,\ 1524,\ 1721,\ 1801,\ 1873,\ 2685,\ 2693,\ 3129,\ 3357,\ 3497.
\end{align*}
The columns \(3707,1475,48,2455,3685,2339\) take the first model to
the standard \(A\). The columns \(65,3247,2509,783,3324,891\) take
the standard \(B\) to the second model. Thus the two changes of basis
go in opposite directions. We use the basis \(1,z,z^2\) in each
copy of \(\F_{64}\), where \(z^3+z+1=0\). The cubic has no root
in \(\F_4\).

The first formula works over any field containing a primitive cube
root of unity. In \(\mathbb Z[\omega]\) take, for each four-subset,
the first coordinate minor of order four in lexicographic row order
whose norm belongs to \(\{1,3,9,27,81\}\). The counts obtained by
\texttt{model.py} are \(1233,2679,1572,450,51\), totaling
\(\binom{21}4\).
The norm of \(a+b\omega\) is \(a^2-ab+b^2\). Such a minor remains
nonzero under every specialization in characteristic different from
three. The three last-coordinate triples of \(Z^jp\) form a Vandermonde
matrix, so the set spans. This observation concerns independence and
does not assert maximality over other fields.

\subsection*{The classical code and a way to tell the two sets apart}

The quaternary
constacyclic families of distance five go back to Gevorkyan,
Avetisyan and Tigranyan~\cite{GAT} and Dumer and
Zinov'ev~\cite{DZ}. The even-parameter family has length
\((2^m-1)/3\) and redundancy \(m\)~\cite{SS}. Here \(m=6\).
Kschischang and Pasupathy~\cite[\S II]{KP} tabulated the best
quaternary constacyclic codes up to length 50. We identify \(B\)
directly with the code listed under KPm by Grassl~\cite{Gr}, independently
of Theorem~\ref{class}.

Put \(\alpha=z+\omega\). Since \(\alpha^{21}=\omega\) and
\(\alpha^9=1+z+z^2\ne1\), the order of \(\alpha\) is 63. The
generator in the table is
\[
  g(T)=T^6+\omega^2T^5+T^4+\omega^2T^2+T+\omega^2 .
\]
Its roots are \(\alpha^a\) for
\(a\in I=\{1,4,16,-2,-8,-32\}\), as one checks by substitution
at \(\alpha\) and \(\alpha^{-2}\) and taking fourth powers.
All six are roots of \(T^{21}-\omega\). The check columns
\((\alpha^j,\alpha^{-2j})\), \(0\le j<21\), represent \(B\).
A word \((c_j)\) lies in the kernel precisely when
\(\sum_j c_j T^j\) vanishes at \(\alpha\) and \(\alpha^{-2}\),
or equivalently is divisible by \(g\).

There is a short way to distinguish the two models even before
enumerating sections. Write \(C\) for the matrix of 21 columns and
\(C^{(2)}\) for its entrywise square. The rank of
\(C(C^{(2)})^{\mathsf T}\) is invariant under \(G\), since each
nonzero column scale has cube one. In the first model this product
is \(\operatorname{diag}(I_3,0)\). Indeed, summing over \(j\) kills
terms with different coordinate indices modulo three. Summing over
\(i\) then gives the same \(2\times2\) block at each index. The
vectors \(p,r\) each contribute the all-ones block, so only the
three coordinate points remain.

In the second model extend scalars to \(\F_{64}\) and replace
the three coordinate rows of each field element \(u\) by the rows
for \(u,u^4,u^{16}\). This change of basis is invertible since the
three conjugates of \(z\) are distinct. The entry at \(a,b\in I\)
of the resulting product is
\(\sum_{j=0}^{20}\alpha^{j(a+2b)}\). It is one if
\(a\equiv-2b\bmod 63\) and zero otherwise, by the geometric sum.
Since multiplication by \(-2\) permutes \(I\) modulo 63, this
matrix has rank six. Thus the two six-dimensional row codes have
Hermitian hull dimensions three and zero, respectively.

\section{Reducing to nine sections}\label{sections}

A solid contains at most five points of a four-general set.
If there were six, use four of them as coordinate points.
The last two would have no zero entries, and their coordinatewise
ratios would have to be distinct. An equality of two ratios would
put those two points and the other two coordinate points in a plane.
There are only three nonzero scalars.

Call five dependent points a \emph{circuit}. In a hyperplane
\(\PG(4,4)\), every four-general set of size at least seven contains
a circuit. Otherwise any five points form a basis and the same ratio
argument with five coordinates applies to the next two points. After
a change of coordinates the circuit and one further point are
\[
    F=\{e_0,e_1,e_2,e_3,e_0+e_1+e_2+e_3\},\qquad e_4.
\]
The further point lies outside the solid of \(F\) by the solid bound.
Here \(e_i\) denotes the \(i\)th coordinate point.

\begin{lemma}\label{small}
The numbers of four-general point sets in \(\PG(4,4)\) containing
\(F\cup\{e_4\}\), in sizes \(6,7,\ldots,12\), are
\[
      1,\quad150,\quad5220,\quad39\,720,\quad42\,660,\quad2160,\quad0 .
\]
\end{lemma}
\begin{proof}[Finite computation]
For a set of \(h\) columns mark the sums supported on at most two
columns, allowing all nonzero coefficients. All
\(1+3h+9\binom h2\) expressions, including zero, must have distinct
values. Indeed, a collision gives a dependence, and every dependence on
at most four columns splits into a collision. Starting with the six
fixed columns, try successive columns in increasing order, inserting
only the sums involving the new column. Undo these insertions on
return. The solid bound restricts the extra columns to those with
last coordinate nonzero. There are 150 possible first additions.
The recursion in \texttt{classify\_independent.cpp} gives the stated
counts and saves the lists for sizes at least nine. In particular the
largest hyperplane section in the ambient problem has size at most 11.
\end{proof}

A 21-point four-general set in \(\PG(5,4)\) must contain a circuit.
Otherwise projecting from one of the points would give twenty
four-general points in \(\PG(4,4)\). A dependence after projection
would lift to one on at most five points. The five hyperplanes on
the solid of a circuit partition the sixteen outside points among them.
At least one contains four or more of these points. We can therefore
start with a hyperplane section of size \(h\in\{9,10,11\}\).

\subsection*{Which anchored sections are equivalent?}

Take each circuit in a section, order its five points, and choose any
sixth point of the section. Normalize the ordered circuit to the displayed
frame and the sixth point to \(e_4\). For a fixed field automorphism the
map on the solid is unique up to a common scalar. The image of the sixth
vector has three possible relative scales. Both field automorphisms are
allowed. Conversely every equivalence to an anchored section occurs this
way by taking preimages of the six anchors.

The function \texttt{normalizations} in \texttt{geometry.py} generates
these images. The sets
generated by the nine representatives in \texttt{sections.json} are
disjoint and exhaust the lists in Lemma~\ref{small}. The second column
below counts circuits in one section. The third counts distinct anchored
sections in its orbit.
\begin{center}
\begin{tabular}{crrrr}
\toprule
Section & Circuits & Anchored & Extensions per section & Product\\
\midrule
\(11_0\)&55&2160&0&0\\
\(10_0\)&30&\(13\,500\)&0&0\\
\(10_1\)&30&\(10\,800\)&0&0\\
\(10_3\)&31&\(11\,160\)&0&0\\
\(10_{12}\)&32&7200&0&0\\
\(9_0\)&15&\(21\,600\)&108&\(2\,332\,800\)\\
\(9_4\)&16&\(11\,520\)&108&\(1\,244\,160\)\\
\(9_6\)&16&5760&576&\(3\,317\,760\)\\
\(9_{14}\)&14&840&0&0\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Extending a section}

Fix the hyperplane \(H_0=\{x_5=0\}\) and put one outside point at
\(e_5\). Any equivalence of sections extends to the ambient space while
fixing \(e_5\). We count actual sets, with no quotient in this step.
Starting from the \(h+1\) fixed points we seek \(20-h\) further points
off \(H_0\). First remove points in planes through three fixed points.
Join two surviving candidates when no plane contains both and two fixed
points. At each step keep only adjacent candidates. Whenever three new
points and one fixed point would be coplanar, selecting the first two
excludes the third. Selecting three new points also excludes the plane
they span. These are all ways a dependence can first arise.

For clarity, the second implementation uses affine columns \((u,1)\)
with \(u\in\F_4^5\). Let \(D_i\) consist of all sums supported on at
most \(i\) section columns. The fixed affine point is the origin.
A new point must lie outside \(D_2\). For two new points \(u,v\)
we require \(u+v\notin D_2\) and \(u+\alpha v\notin D_1\) for
\(\alpha=\omega,\omega^2\). With \(u,v\) chosen and a third candidate
\(w\), exclude the span of \(u,v\) and the four cosets
\[
     \alpha u+(1-\alpha)v+D_1,\qquad \alpha\in\F_4 .
\]
These tests follow by setting the last coordinate of a linear relation
equal to zero. Four new affine points must avoid an affine plane.

Both searches use a proper coloring of the candidate graph. Order
vertices by increasing color and branch in reverse order. A clique in a
remaining prefix has at most as many members as colors in that prefix,
so a prefix below the target can be discarded. Each possible extension
has a unique last member in the order. There is no random cutoff.

We first exclude sizes 11 and 10 without restricting any other section.
Only then, for size nine, do we forbid a tenth point in any hyperplane.
This order matters. The driver \texttt{search.py} runs
\texttt{enumerate.cpp} and \texttt{enumerate\_affine.cpp}. They give
identical sorted lists of extensions, including all empty lists, for
each of the nine inputs.
The last two columns in the table give a total of
\[
                         N=6\,894\,720
\]
sets containing \(F\), \(e_4\) and \(e_5\) and meeting \(H_0\) in
nine points.

\section{Counting markings}\label{mass}
\begin{proof}[Proof of Theorem~\ref{class}]
The standard representatives have 72 and 63 sections of size nine,
respectively. This gives a second way to distinguish their orbits.
To bound a stabilizer using only the incidence of these sections,
distinguish the point labeled 1
in \(A\), or the ordered pair \(1,4\) in \(B\). In \(A\) there are 18
possible images of the point incident with 31 sections. In \(B\)
there are 252 possible images of the ordered pair lying together in
11 sections.

Give the marked points individual colors and the remaining points one
common color. Replace each point's color by its old color together with
the multiset, over sections through the point, of their multisets of
point colors. The first two rounds produce 9 and 21 colors for \(A\),
and 12 and 21 for \(B\). Thus an automorphism fixing the marks fixes
the entire configuration pointwise. It is the identity in \(G\).
Indeed, fixing the coordinate points leaves a diagonal map followed by
a field automorphism. Fixing 85 equalizes the first four diagonal entries.
The point 329, with digits \((1,2,0,1,1,0)\), forces trivial field
action and equalizes the fifth entry. A further point with both last
coordinate and some earlier coordinate nonzero equalizes the last.

The matrices in \texttt{classes.json} reach both upper bounds. The
permutation tests in \texttt{verify.py} check commuting direct factors.
One factor is \(S_3\) in each example, generated by an element of order
three and a semilinear involution inverting it. The other factor in
\(A\) is cyclic of order three. In \(B\) it has generators \(a,b\) of
orders seven and six satisfying \(bab^{-1}=a^3\). Since 3 generates
the units modulo 7, this is the affine action of the multiplicative
group on the translations of \(\F_7\). These presentations bound
the orders by 18 and 252 respectively. Enumeration of the
generated permutations attains these orders. In each group half the
elements are linear, so neither orbit splits under the linear subgroup.

For a configuration \(Y\) let \(c(Y)\) count pairs consisting of a
nine-point section and a circuit in that section. Order the circuit,
choose one further point inside the section and one outside. There are
\(5!\cdot4\cdot12\,c(Y)\) markings. Each can be sent to the fixed
anchors by exactly \(2\cdot3^2\) projective semilinear maps. The factor
two chooses a field map, and the two remaining vector scales are
independent. Conversely, a map giving an anchored image meeting
\(H_0\) in exactly nine points determines the marking by pullback.
Every such image is counted
\(|\St_G(Y)|\) times. Directly counting circuits in the two examples gives
\[
 5!\cdot4\cdot12\cdot18
   \left(\frac{1125}{18}+\frac{1008}{252}\right)
   =6\,480\,000+414\,720=N.
\]
Every orbit contributes positively, proving that the two examples
exhaust the possibilities. Finally, count the planes spanned by triples
through each exterior point. The minima are 5 and 8. Hence neither
example extends.
\end{proof}

\section{Intersections of maximum sets}\label{distribution}

How much of a maximum set determines the rest? For a fixed set of
type \(a\), let \(n_i(a,b)\) be the number of distinct sets of
type \(b\) meeting it in \(i\) points.

\begin{theorem}\label{overlap}
The upper end of the intersection distribution is
\[
\begin{array}{crrrr}
 \toprule
 i&A,A&A,B&B,A&B,B\\\midrule
 12&8174&621&8694&910\\
 13&480&18&252&0\\
 14&54&0&0&0\\
 15&9&3&42&0\\
 16\text{--}20&0&0&0&0\\
 21&1&0&0&1\\\bottomrule
\end{array}
\]
In particular every sixteen points of a maximum set determine it
uniquely. The full table is in \texttt{distribution.csv}.
\end{theorem}
\begin{proof}
Classify the nonempty subsets of the two representatives by
semilinear projective equivalence in their spans. For each type \(D\)
write \(f_a(D)\) for its number of occurrences in representative \(a\),
\(r(D)\) for the vector rank and \(h(D)\) for its stabilizer order
in that span. Include the field automorphism flag even in rank one,
where it acts trivially on the point.

Put \(M_0=|G|=\tfrac23\prod_{j=0}^5(4^6-4^j)\). For \(k>0\) set
\[
 M_k(a,b)=\sum_{|D|=k} f_a(D)f_b(D)h(D)
                   \prod_{j=r(D)}^5(4^6-4^j).
\]
For a prescribed pair of subsets of type \(D\), there are \(h(D)\)
maps of their spans taking one to the other, hence \(3h(D)\)
semilinear lifts. Each further basis vector can go to any vector
outside the span already chosen. Passing to projective maps then
divides the count by \(|\F_4^*|=3\), giving the displayed factor.
Therefore \(M_k\) counts the
\(k\)-subsets of an intersection summed over all group elements taking
\(b\) to an image. Binomial inversion yields
\[
 n_i(a,b)=\frac{1}{|\St_G(b)|}
           \sum_{k=i}^{21}(-1)^{k-i}\binom{k}{i}M_k(a,b).
\]
The denominator belongs to the moving set.

Here is the recursion for the type table in
\texttt{intersections.cpp}. Independent sets of rank \(r\) form one
type with order \(2r!\,3^{r-1}\). For a dependent set some deletion
has full rank in its span. Choose the first such deletion type in a
fixed order. For every deletion of this type transport the remaining
points to the stored representative, then place the deleted point in
its orbit under the representative's stabilizer. For each parent
type we label an orbit by the integer encoding of its first queried
point and retain that label throughout the run. Take the least label
among the eligible deletions. The pair of choices is then invariant
under equivalence.
Conversely, agreeing choices transport the whole sets to the same
representative.

To recover the stabilizer, retain one transport \(R_j\) for each
deletion giving both choices, sending the deleted point to the same
point \(v\). For a fixed \(R_0\), the maps \(hR_jR_0^{-1}\), as
\(h\) ranges over the parent stabilizer fixing \(v\), form the
stabilizer of the stored child representative. The preimage of
\(v\) determines \(j\), so the lists are
disjoint. This completes the induction. There are \(53\,797\) nonempty
types across both representatives. All subset totals and the inverted
moments are checked by \texttt{distribution.py}.

For a second check, \texttt{extensions.cpp} takes each
\(i\)-subset of one representative up to its stabilizer,
\(12\le i\le20\). Complete
the subset using only points outside that representative. The same
plane test and coloring bound apply. Distinguish the resulting sets
by their numbers of nine-point sections and weight by the size of the
initial subset orbit. Each target has a unique intersection with the
source. This independent count gives all four columns of the table.
\end{proof}

\section{Six-point exchanges}\label{exchanges}

An exchange replaces exactly six points of a maximum set and keeps
the result four-general. A \emph{mixed} exchange changes its type.
Theorem~\ref{overlap} shows that no smaller change is possible.

\begin{theorem}\label{connected}
The mixed exchange graph on actual maximum sets is connected.
Its degrees on \(A\) and \(B\) are 3 and 42. Identifying \(A\)-vertices
with the same neighborhood gives the incidence graph of a linear
3-uniform hypergraph of degree 14 on the \(B\)-vertices. Every
identified class has three members.
\end{theorem}
\begin{proof}
Take the standard \(A\) and the image \(B'\) of the standard \(B\)
by coordinate squaring followed by the matrix with columns
\[
               2264,\ 696,\ 2,\ 3707,\ 1024,\ 278 .
\]
Their intersection has size 15. Let \(K,J\) be the respective
stabilizers in \(G\). The orbits \(KB'\) and \(JA\) have sizes
3 and 42. By Theorem~\ref{overlap} these are all their mixed neighbors.

The subgroup generated by \(K,J\) preserves the connected component
of this edge. To check it is all of \(G\), stabilize in turn the six
coordinate points, their sum and the point labeled 9.
The successive orbit lengths found are
\[
            1365,\ 1364,\ 1360,\ 1344,\ 1280,\ 1024,\ 243,\ 2 .
\]
Their product equals \(|G|\). Lower bounds on these lengths suffice.
Indeed, at each step the program records a transport \(g_u\) from the
current point to each point \(u\) reached. For a generator \(s\), the
map \(g_{su}^{-1}s g_u\) fixes the current point and all preceding
ones. Even a subset of these maps gives a valid lower bound at the
next step. This verifies generation, and the component contains both
full orbits.

Starting at \(A\), the \(3\cdot41\) nonreturning mixed two-step walks
have 117 endpoints reached once and two reached three times. The latter
two have exactly the same three neighbors as \(A\). Starting at \(B'\),
the \(42\cdot2\) walks have 28 endpoints, each reached three times.
These counts are obtained by transporting the two neighbor lists by
one stabilizer element per orbit image. Thus the three copies of a
neighborhood account for every common neighbor of any two of its
\(B\)-vertices. Distinct resulting triples share at most one vertex,
and the degree is \(42/3=14\).
\end{proof}

\begin{corollary}\label{fifteen}
Every fifteen-point subset is contained in at most two maximum sets.
\end{corollary}
\begin{proof}
For the standard \(A\), the collineation with columns
\(555,64,2625,4,2367,2069\) gives a same-type neighbor. Its \(K\)-orbit
has size nine, completing the list of twelve neighbors. The 42
neighbors of \(B'\) are all mixed. Within either list any two distinct
members meet in at most twelve points, by direct intersection of the
listed images. Three different completions would form a triangle in
the exchange graph.
\end{proof}

\subsection*{What a mixed exchange changes}

Each triple in Theorem~\ref{connected} gives three \(B\)-sets and
three \(A\)-sets. Their union \(U\) has size 30 and their common
intersection \(T\) has size three. Arrange the remaining 27 points
in a \(3\times3\) array of triples. The three \(A\)-sets omit one row
each, and the three \(B\)-sets omit one column each. Indeed, compute
the unions and intersections of the two triples of sets at the fixed
edge above. Both unions are \(U\), both intersections are \(T\), and
each omitted row meets each omitted column in three points.
The mixed edges form one orbit, so this description holds throughout.

Exactly six maximum sets lie in \(U\). A maximum set in \(U\)
meets the three \(B\)-sets in \(U\) in at least \(2\cdot21=42\)
points counted with multiplicity, since each point occurs at least
twice. By Theorem~\ref{overlap}, a fourth \(B\)-set would give at
most \(3\cdot12=36\). A further \(A\)-set would meet at least two
of the three in 15 points,
since \(15+13+13<42\) and 14 is absent from the mixed column.
Theorem~\ref{connected} already accounts for all their common neighbors.

There is also a local check that does not use the intersection table.
The 27 points outside \(T\) are partitioned by nine collinear triples.
A maximum set in \(U\) must omit one point of each and keep \(T\).
Among the 27 points, 18 further noncollinear triples span planes
meeting \(T\). Each such triple must also lose a point. Of the
\(3^9\) possible choices exactly the six row and column deletions
meet all these constraints. Finally the 14 grids through a given
\(B\)-set meet pairwise in that set. Their cores comprise seven
distinct triples partitioning the \(B\)-set. Each core occurs
\(14/7=2\) times. Indeed, \(J\) is transitive on the grids through
\(B'\) and each grid determines its core as the intersection of
its six maximum sets.
The seven planes spanned by the triples are pairwise disjoint.
All these small incidence checks are in \texttt{exchanges.py}.

\section{Exchanges within a single orbit}\label{within}

The transitive sets have no same-type exchanges. For the other orbit
the mixed moves are essential to travel between components.

\begin{theorem}\label{aonly}
The graph of six-point exchanges restricted to \(A\) has
\(1\,225\,145\,585\,664\,000\) components. Each is a bipartite
9-regular graph on \(98\,304\) vertices, of diameter 12.
\end{theorem}
\begin{proof}
Write \(g\) for the linear map in Corollary~\ref{fifteen}. A component
is an orbit of \(H=\la K,g\ra\). Indeed, the neighbors of \(hA\)
are \(hkgA\) for \(k\in K\). Right multiplication by \(K\) does not
change the current set, and positive powers of \(g\) include its
inverse since the group is finite.

In the coordinates of the first model every generator preserves
the first coordinate plane. Retain its field automorphism and the two
diagonal blocks of its upper block triangular matrix, taken up to
a \emph{single common} nonzero scalar. This defines a homomorphism
\(\pi\) whose kernel consists of translations
\[
          (u,v)\longmapsto (u+Dv,v),\qquad D\in\F_4^{3\times3}.
\]
Here only the matrices \(D\) that occur in \(H\) are allowed. They
add as binary vectors of length 18.

The following gives details of the small calculation in
\texttt{components.py}. Generate the image, retaining a lift \(h_i\)
for every element \(i\) of the image. For every generator \(s\) form
\[
        h_{\pi(s)i}^{-1}s h_i .
\]
These translations generate the kernel. Take \(h_1=1\).
Positive words suffice since the group is finite.
Factor a word from right to left, replacing each partial product by
its chosen lift followed on the right by a kernel element. The next
step multiplies the latter on the left by the displayed translation.
Words of trivial projection finish with the identity lift.

The image has 108 elements and the kernel has binary dimension 14.
The projection is injective on \(K\). Thus the component order is
\(108\cdot 2^{14}/18=98\,304\), and there are
\(|G|/(108\cdot 2^{14})\) components. For the distance calculation take
six representatives \(r_i\) of the left cosets of \(\pi(K)\) in \(\pi(H)\),
lifted to \(H\). Every vertex of the component has a unique expression
\(t r_i A\), with \(t\) in the kernel. Reduce each \(r_i k g\) to
\(t' r_j k'\) with \(k'\in K\). The corresponding neighbor is
\((t+t') r_j A\). Keeping the nine distinct moves at each state gives
three moves to each adjacent state of a \(K_{3,3}\) on the six
states. Its two-coloring pulls back to a two-coloring of the component.
A breadth-first search gives the following level sizes from one vertex.
\[
\begin{array}{crrrrrrr}
\toprule
\text{distance}&0&1&2&3&4&5&6\\ \midrule
\text{size}&1&9&63&408&1944&7119&16\,467\\[2pt]
\text{distance}&7&8&9&10&11&12\\ \hline
\text{size}&26\,307&26\,577&15\,264&4097&45&3\\
\bottomrule
\end{array}
\]
Transitivity of the component gives the diameter. A separate search
in \texttt{walk.py} visits the actual 21-point sets, starting at
\(A\) and transporting its nine neighbors along each new path. It
gives the same levels without using the quotient or its order.
\end{proof}

\section*{Verification and scope}
The proofs use exact finite computations. In the accompanying
repository\footnote{\url{https://github.com/king-tero/pg54-four-general-classification}}
\texttt{replay.py} repeats the section census and checks the witnesses
and the accounting using the saved extensions and subset types.
It does not check exhaustion of those lists. To regenerate the
extensions run \texttt{search.py}, and to reconstruct the subset
types run \texttt{distribution.py}. Its \texttt{--direct} option
also recomputes the large intersections by a second method.
The results have not been formalized in a proof assistant.

\paragraph{Disclosure.} AI assisted the research, implementation and writing.

\end{document}